\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\title{Cyclotomic descent and geometric support at finite precision}
\author{Christopher D. Long}
\date{29 December 2026, revised 31 December 2026}
\hypersetup{pdftitle={Cyclotomic descent and geometric support at finite precision},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{{\mathbf Q_\ell}}
\newcommand{\Z}{\mathbf Z_\ell}
\newcommand{\D}{\mathbf Q_\ell/\mathbf Z_\ell}
\newcommand{\im}{\operatorname{im}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv #1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\begin{document}
\maketitle
\begin{abstract}
For a Tate class at finite precision we measure the orbit of a presentation by
Milnor symbols under a fixed procyclic group. We compute the minimum orbit
at the generic point. If the rational class is nonalgebraic,
consider the last coniveau step admitting presentations at all precisions.
At this step every presentation at precision $n$ has orbit of size at
least $\ell^{n-O(1)}$. Torsion in cohomology with
supports gives a second obstruction. In the weak Lefschetz range we construct
one support that works at every finite level for all transverse unions of
smooth ample complete intersections. A plane on a quadric fourfold shows
why even one isolated singularity matters. For singular supports one step
from cycles we bound the loss of precision by boundary classes and torsion
on alterations. We do not establish the existence of small orbits or
suitable supports in general.
\end{abstract}

\section{Residual precision}
Suppose a multiple $\ell^q b$ of a Tate class has a geometric support
modulo $\ell^a$. What can be recovered when both $a$ and $q$ vary?
We call $n=a-q$ the residual precision for $0\le q<a$. Theorem~\ref{step}
measures the cost of increasing the codimension of a support by one.
Theorem~\ref{torsion} measures the difference between supports at finite
precision and rational supports. Theorem~\ref{arr} gives a class of
unions for which this second difference is uniformly bounded, even with
no bounds on the degrees or number of components.

Let $K$ be finitely generated over its prime field, $\ell$ invertible in $K$, $X/K$ smooth projective geometrically integral of dimension $d$, $Y=X_{\bar K}$ and $1\le r\le d$. Write $G=G_K$, $R_a=\mathbf Z/\ell^a$, $D=\D$, and
\[
 H=H^{2r}_{\rm et}(Y,\Z(r)),\qquad
 M=H^{2r}_{\rm et}(Y,D(r)),\qquad b\in H^G.
\]
An invariant rational class may first be scaled to have such a lift by killing the finite torsion in $H$. Write $x_n=b/\ell^n\in M$ for the image of $\ell^{-n}b$ from rational cohomology, including $x_0=0$. Let $N^c$ denote geometric coniveau, defined by vanishing off a closed set of codimension at least $c$. We use \'etale cohomology throughout.
Write $R_a(j)=\Z(j)/\ell^a$ and $D(j)=\varinjlim_a R_a(j)$.
The injection $R_a(j)\to R_{a+k}(j)$ multiplies a lift by $\ell^k$
in the twisted lattice. This convention applies to the whole twist,
including when $j>1$.

\begin{lemma}\label{res}
$x_n\in N^cM$ if and only if for some $a\ge n$, $a\ge1$, the class $\ell^{a-n}b\bmod\ell^a$ has coniveau at least $c$. The following are equivalent.
\begin{enumerate}
\item $b$ is rationally algebraic over $K$ (in the $\Q$-span of cycles).
\item $x_n\in N^rM$ for unbounded $n$.
\item $x_n\in N^rM$ for all $n$.
\end{enumerate}
\end{lemma}
\begin{proof}
On any fixed open, cohomology with $D(r)$ is the filtered colimit with transition multiplication by $\ell$. Hence the vanishing has a finite witness, possibly at a higher level. Supports at larger residual precision give supports at every smaller one by multiplication. In degree $2r$, purity and removal of subsets of codimension $>r$ identify $N^rM$ with the sum of the images of cycle classes times $D$. Equivalently it is the image in $M$ of the rational geometric cycle subspace. In the quotient of rational cohomology by that subspace, the projection of $H$ is a lattice. A vector divisible in that lattice by arbitrarily high powers is zero. For descent choose a finite extension $L/K$ defining all cycles
in a rational expression for $b$. Push to $X$ and divide by $[L:K]$.
After base change the sum over embeddings has multiplicity $[L:K]_{\rm insep}$,
so the resulting class is $b\otimes1$ by invariance.
\end{proof}

For $c\le r$ let $m_c$ be the supremum of the $n$ with $x_n\in N^cM$. Thus $m_0=\infty$ and the sequence is nonincreasing. Lemma~\ref{res} keeps track of the loss from a multiplier. In particular it does not identify a zero in $D$ with a zero at the original finite level.

\section{One step by cyclotomic descent}
Choose $\sigma\in G$ generating a closed procyclic pro-$\ell$ subgroup $P\simeq\Z$ with $u=\chi_\ell(\sigma)$ of infinite order, $u\equiv1\bmod\ell$ and $u\equiv1\bmod4$ if $\ell=2$. Such a choice exists since the cyclotomic image is open. The field of algebraic constants is a number field or a finite field, and in positive characteristic a power of its cardinality generates an open subgroup of the principal units. Lift a nontorsion principal unit in the image and take the pro-$\ell$ factor of the closed procyclic group generated by the lift. In characteristic zero openness follows from finiteness of the intersection with the cyclotomic tower. For $s>0$ set
\[
 e_s=v_\ell(u^s-1)=v_\ell(u-1)+v_\ell(s),\qquad
 v_\ell(u^{s\ell^h}-1)=e_s+h .
\]
These equalities follow by binomial expansion.

Fix $c<r$ and set $s=r-c$. For $x\in N^cM$ choose a closed support $Z$ of codimension at least $c$ and a lift $\xi\in H_Z^{2r}(Y,D(r))$. At the generic points $z$ of its codimension $c$ components take the purity images
\[
 y_z\in H^{2s}(\kappa(z),D(s)).
\]
They are obtained on disjoint smooth dense pieces by removing a subset of codimension $\ge c+1$ and taking the direct limit. If all are zero, after further shrinking the pieces the lift vanishes there. Localization then gives $x\in N^{c+1}M$. We use the implication for an actual lift, without identifying a graded piece with a direct sum of field groups.

Choose a generator $t$ of $\Z(1)$ and put $y_z^+=y_z\otimes t^{\otimes s}$ in twist $2s$. Each $y_z^+$ is the image of a finite sum of Milnor symbols
at a common level. We need symbol generation over any field of characteristic
different from $\ell$, in the twist equal to the degree. At level one this
follows from the norm residue theorem \cite[Theorem~1.12]{NR}. At higher
levels reduce modulo $\ell$ and subtract lifts of symbols using the same
functions. By exactness the remainder comes from the preceding level,
whose symbols enter as $\ell$ times their lifts. This gives the assertion
by induction.

A \emph{presentation} includes $Z,\xi$ and these sums. Define its height $h$ to be the least nonnegative integer such that $\sigma^{\ell^h}$ fixes each labelled generic point carrying a nonzero sum and each rational function used there, omitting zero sums. Finite definition makes $h$ finite. Thus $\ell^h$ is the orbit size of the ordered, labelled symbol data under $P$. For descent alone one may fix functions up to constant factors, since $\bar K^\times$ is $\ell$-divisible. We use exact fixing in minimizing $h$.

\begin{theorem}\label{step}
If $x\in(N^cM)^P$ has a presentation of height $h$, then
\[
                 \ell^{e_s+h}x\in N^{c+1}M.
\]
The same implication holds directly with $R_a$ coefficients and symbols at that level. For either version it suffices that $\sigma^{\ell^h}$ fix the tuple of twisted generic classes, allowing permutation of components.
\end{theorem}
\begin{proof}
Put $\tau=\sigma^{\ell^h}$. On the union of the two supports $Z\cup\tau Z$ form the class $\tau\xi-u^{-s\ell^h}\xi$, using the natural maps enlarging supports. Extend the tuples by zero on missing components. The equality
$\tau y_z^+=y_{\tau z}^+$ gives $\tau y_z=u^{-s\ell^h} y_{\tau z}$ since
$\tau t=u^{\ell^h}t$. Thus the generic entries of the difference vanish. Its image in ordinary cohomology is $(1-u^{-s\ell^h})x$. The preceding localization argument and division by a unit prove the assertion. No invariance of $\xi$ is required.
\end{proof}

In particular this constructs the next support by discarding the dense pieces on which the difference vanishes. No transfer by the degree of a common field of definition is needed. At finite level one can repeat the construction $r$ times, choosing new lifts after each step. The total lost precision is at most $\sum_{c=0}^{r-1}(e_{r-c}+h_c)$, with heights for the successive classes.

\begin{corollary}\label{critical}
If $b$ is not rationally algebraic there is a unique $c<r$ with $m_c=\infty$, $m_{c+1}<\infty$. For every $n$ every presentation of $x_n$ at that step satisfies
\[
                h\ge n-m_{c+1}-e_{r-c}.
\]
Consequently a sufficient and necessary test for rational algebraicity is the following. At each $c<r$ with $m_c=\infty$, there are presentations of $x_n$ with $n-h$ unbounded. These tests can use different subsequences.
\end{corollary}
\begin{proof}
The critical index exists by Lemma~\ref{res}. Apply Theorem~\ref{step} and $\ell x_n=x_{n-1}$. Conversely if $b$ is algebraic all the $x_n$ have support in codimension $r$, so the earlier generic tuples can be empty.
\end{proof}

\paragraph{Geometric size.}
For a presentation count all conjugates under $P$ of its labelled codimension $c$ components and the prime divisors in the zeros and poles of its functions on their projective normalizations, recording the component label but ignoring multiplicity. If this union has size $B\ge1$, the action on it has order at most $\ell^{\lfloor\log_\ell B\rfloor}$ since a cyclic $\ell$-group acts by cycles of $\ell$-power lengths. After that power all functions are fixed up to constants by properness and normality. Hence at the critical step
\[
                    B\ \ge\ \ell^{n-m_{c+1}-e_{r-c}}
                \qquad(n>m_{c+1}+e_{r-c}).
\]
The bound counts the orbit closure. A single divisor over a large extension can have many conjugates.

\section{The exact first step}
For $c=0$ the generic image is canonical. Write $F=\bar K(X)$ and let $\ell^{d_n}$ be the order of $x_n|_F$.
\begin{theorem}\label{exact}
The minimum height at the first step is
\[
 h_{\min}(n)=\max(0,d_n-e_r),\qquad
 d_n=\max(0,n-m_1),
\]
where the second expression is zero if $m_1=\infty$. If $m_1<\infty$, then $n-h_{\min}(n)=m_1+e_r$ for all sufficiently large $n$.
\end{theorem}
\begin{proof}
The kernel of restriction to $F$ is $N^1M$ by continuity for torsion coefficients. This gives $d_n$, and Theorem~\ref{step} gives the lower bound. If $d_n=0$ use the empty sum. Otherwise the twisted generic class $y^+$ has order $\ell^{d_n}$. It has a unique representative at level $d_n$ in $H^{2r}(F,R_{d_n}(2r))$.
Indeed, for $m\ge1$ and $a,j\ge1$ consider
\[
 0\longrightarrow R_a(m)\xrightarrow{\ell^j} R_{a+j}(m)
       \longrightarrow R_j(m)\longrightarrow0 .
\]
Over $F$, the last map is surjective on degree $m-1$ cohomology.
Trivialize one twist by compatible roots of unity in $F$ and lift
symbols in degree $m-1$ using the same functions (in degree zero lift scalars).
The connecting homomorphism is therefore zero. Passing to the limit,
$H^m(F,R_a(m))$ injects into $H^m(F,D(m))$. Its image is the
$\ell^a$-torsion by the sequence for multiplication by $\ell^a$ on
$D(m)$. This identification is equivariant since the coefficient maps
are canonical, even though the auxiliary trivialization need not be.
The same argument works over each geometric component field $\kappa(z)$.

Let $h=\max(0,d_n-e_r)$. The twisted representative is fixed by $P_h=\overline{\langle\sigma^{\ell^h}\rangle}$ by the valuation formula and uniqueness. The extension $F/F^{P_h}$ is Galois with group $P_h$ since every element has finite orbit with open stabilizer and the action is faithful on constants. Indeed the finite orbit polynomials are separable and split in $F$, and the action has closed image by compactness. The fixed field description then gives the entire Galois group. Hochschild--Serre and $\mathrm{cd}_\ell(P_h)=1$ \cite{Serre} give a surjection
\[
 H^{2r}(F^{P_h},R_{d_n}(2r))
 \longrightarrow H^{2r}(F,R_{d_n}(2r))^{P_h}.
\]
Apply symbol generation over the fixed field, in the full symbol twist. This produces functions fixed term by term as required.
\end{proof}

\begin{corollary}\label{first}
If $m_1=\infty$, then $b\bmod\ell^n$ has geometric coniveau at least one at its original level for every $n\ge1$. If $m_1<\infty$, dividing the maximal order $\ell^n$ by the actual order of its generic restriction gives exactly $\ell^{\min(m_1,n)}$.
\end{corollary}
\begin{proof}
The finite-level generic cohomology injects into $D$-cohomology, by the same coefficient argument with twists trivialized. Use continuity at the generic point once more.
\end{proof}

\begin{proposition}\label{upper}
At any $c<r$, fix a lift $\xi$ for $x_n$ as in Section~2. The least height for this lift is the least $h$ for which $\sigma^{\ell^h}$ fixes each nonzero labelled entry $y_z^+$ individually, including its generic point. If $b\otimes1\in N^c H^{2r}(Y,\Q(r))$, presentations exist with height at most $n+C$ for a fixed $C$. Thus at a critical step with this additional rational support the minimum is $n+O(1)$.
\end{proposition}
\begin{proof}
Fixing functions fixes the entries. In the other direction $P_h$ acts faithfully and continuously on each stabilized field $\kappa(z)$ since it acts faithfully on the constants. Every element has finite orbit with open stabilizer. The fixed-field argument of Theorem~\ref{exact}, separately at the order of each nonzero entry, realizes it by functions fixed by $P_h$.

For the upper bound take a rational lift on a fixed support. After clearing denominators it is an integral supported class mapping rationally to $\ell^k b$ for fixed $k\ge0$. Divide by $\ell^{n+k}$ and pass to $D$. Some open subgroup of $P$ fixes the components and acts trivially modulo $\ell^2$ on the finite free lattice given by integral supported cohomology modulo torsion. If its generator acts by $1+\ell^2 A$, its $\ell^j$-th power is the identity modulo $\ell^{j+2}$. The cyclotomic twist satisfies the same linear bound. Thus $P_{n+C}$ fixes the twisted generic entries for a uniform $C$, by equivariance of restriction. Apply the first assertion and Corollary~\ref{critical}.
\end{proof}

\paragraph{Why this does not finish descent.}
At the first step varying opens suffice for the finite-level statement. An argument giving a single open for rational vanishing would require a further separation result. At subsequent steps the generic tuple depends on the lift. Invariance of the ordinary class alone does not imply invariance of
a lift. Even the shear $(x,y)\mapsto(x+y,y)$ over $R_a$ has the fixed
quotient vector $y=1$ with no fixed lift.

\section{A second obstruction from cohomology with supports}
For a closed $Z\subset Y$ write $I_Z$ for the image of $H_Z^{2r}(Y,D(r))$ in $M$, and let $W_Z$ be the image with $\Q$ coefficients in $H_{\Q}=H\otimes\Q$. Let $J_Z$ be the image of $W_Z$ in $M$. The coefficient sequence for supports gives a surjection
\[
 H_Z^{2r+1}(Y,\Z(r))_{\rm tors}\twoheadrightarrow I_Z/J_Z.
\]
Indeed the torsion group is the quotient of supported $D$-cohomology by the rational image. These torsion groups are finite by finiteness for $\Z$-cohomology and localization. For $c\ge1$ put $W=N^cH_{\Q}$ and $J=\im(W\to M)$. Define $t_Z$ to be the exponent valuation of $I_Z/(I_Z\cap J)$ for $\codim Z\ge c$, zero for a trivial group. It is at most the exponent valuation of the displayed torsion group.

\begin{theorem}\label{torsion}
Suppose $x_n\in\sum_{j=1}^{k_n} I_{Z_{nj}}$ with all supports of codimension at least $c$. If $n-\max_j t_{Z_{nj}}$ is unbounded, then $b\otimes1\in W$. Conversely membership in $W$ gives such presentations with one fixed support. More generally let $b_1,\ldots,b_f\in H$ be independent modulo $W$ over $\Q$. If all $b_i/\ell^n$ are supported on one $Z$ of codimension at least $c$, the torsion group above has at least $f$ elementary divisors of order $\ge\ell^{n-C}$ for a constant $C$ independent of $Z,n$ when $n>C$.
\end{theorem}
\begin{proof}
In $M/J$ the given sum is killed by the maximum exponent. The rational image in this quotient identifies with $(H_{\Q}/W)/L$ where $L$ is the projected integral lattice. The order of the image of a nonzero projected vector divided by $\ell^n$ is $\ell^{n-O(1)}$. For the simultaneous assertion put the columns of the projected $b_i$ in Smith normal form in $L$. If the nonzero factors have valuations $c_i$, their divided classes generate a sum of cyclic groups of orders $\ell^{\max(0,n-c_i)}$. This is a subgroup of a quotient of the supported torsion above. Take $C=\max c_i$ and apply multiplication by $\ell^{n-C-1}$
for $n>C$. The resulting subgroup still needs $f$ generators and is a
subquotient of the image of this multiplication on the supported torsion.
A subquotient of a finite abelian $\ell$-group needs at most as many
generators as the group. Thus at least $f$ elementary divisors survive. Conversely any vector in $W$ has a fixed rational support, and its divided images lie in $J_Z$ there.
\end{proof}

\begin{corollary}\label{finite}
Suppose $K$ is finite and $r\ge2$. Then $b$ is rationally algebraic
if and only if, for a sequence of integers $n$, one has
\[
 x_n\in\sum_{j=1}^{k_n} I_{Z_{nj}},\qquad
 \codim Z_{nj}\ge r-1,\qquad n-\max_j t_{Z_{nj}}\longrightarrow\infty ,
\]
with $t_Z$ computed for $c=r-1$. Equivalently replace $t_Z$ by the
exponent valuation of $H_Z^{2r+1}(Y,\Z(r))_{\rm tors}$ throughout.
\end{corollary}
\begin{proof}
By Theorem~\ref{torsion} this is exactly membership of $b\otimes1$ in
$N^{r-1}H_{\Q}$. The invariant part of this subspace is algebraic by
Pham \cite[Theorem~1.4]{Pham}, using the finite-field divisor theorem
of OpenAI \cite[Main Theorem]{OpenAI}. Indeed the required divisor assertion is for
smooth projective varieties over finite extensions of $K$ with
$\ell$ invertible. On each such variety the divisor index pairing splits
off the geometric divisor space after a finite extension fixing its
generators. Its orthogonal complement has no fixed vector by divisor Tate,
hence has no eigenvalue one. This also gives semisimplicity at roots
of unity by passing to a further extension. For curves all of $H^2(1)$
is algebraic. Conversely one fixed union of cycle supports works for all
$n$ with either exponent. Since the second exponent bounds the first,
this proves both criteria.
\end{proof}

The bounded-degree criterion, including its formulation on a product with
a generic elliptic curve, is in \cite[Lemma~8 and Theorem~9]{Long}.
Here each support may have arbitrary degree and its exponent may grow
with $n$. The bound involves the maximum over the individual summands.
A bound for each irreducible component of a single supporting union would
not give the required decomposition.

\section{A fixed support for transverse complete intersections}
Fix $1\le c\le r$ and assume
\[
                       2r-2c<d-c .                       \tag{1}
\]
Call a finite collection of closed subsets an arrangement here if each is a smooth codimension-$c$ complete intersection of $c$ ample effective Cartier divisors on $Y$, and every nonempty intersection of $j$ distinct members is smooth of codimension $jc$ in $Y$ (scheme-theoretically). Write $A$ also for its union. For $c=1$ these are simple normal crossings divisors with ample components.

\begin{theorem}\label{arr}
There exists one arrangement $B$, depending only on $Y,c,\ell$, such that for every arrangement $A$ and every $a\ge1$,
\[
 \ker\big(H^{2r}(Y,R_a(r))\to H^{2r}(Y-A,R_a(r))\big)
 \ \subset\
 \ker\big(H^{2r}(Y,R_a(r))\to H^{2r}(Y-B,R_a(r))\big).
\]
This also holds for $D$. There is no bound on the degrees or number of members of $A$. The hypothesis concerns their intersections, and no decomposition of a class on the union is required.
\end{theorem}
\begin{proof}
We first prove a restriction statement with arbitrary finite coefficients $R_a$ and any fixed twist. Let $V$ be smooth projective of pure dimension $v$, $T$ one such complete intersection, and $U$ the complement in $V$ of other members transverse to it and each other as above. Then
\[
              H^k(U)\longrightarrow H^k(T\cap U)
\]
is an isomorphism for $k<v-c$ and injective for $k=v-c$. For $U=V$, the complement of $T$ is covered by $c$ affine opens with affine intersections. Affine vanishing and the cover spectral sequence give vanishing above $v+c-1$. Duality ($R_a$ is self-injective) gives compactly supported vanishing in degrees $\le v-c$, proving the assertion by localization \cite{SGA}. The assertion is void for negative degrees and works componentwise.

Induct on the number removed. Delete the last member $S$ from the previous open $U'$. Compare the Gysin sequences for $U'$ and $T\cap U'$. The localization triangles are natural. Under purity, pullback on the supported terms is ordinary restriction with the common shift and twist. Indeed for these transverse smooth pairs one may check the map of purity sheaves in \'etale coordinates, where the two immersions use disjoint blocks of parameters. The local fundamental class is the product of the parameter classes and restricts to the corresponding product. The top sequence has terms
\[
 H^{k-2c}(S')\to H^k(U')\to H^k(U)\to
 H^{k-2c+1}(S')\to H^{k+1}(U'),\qquad S'=S\cap U',
\]
with the two support twists lowered by $c$. On $S$ the induction threshold is $v-2c$ since $T\cap S$ is the restriction of the complete intersection to $S$. For $k\le v-c$ the first vertical map is surjective and the fourth injective,
since $k-2c<v-2c$ and $k-2c+1\le v-2c$. For $k<v-c$ the fourth is also surjective and the last injective. Together with induction on $U'$ this gives both claims by exactness. If $v<2c$ both support terms have negative degrees. For $v\ge2c$, the restricted ample equations define an arrangement
on $S$. Indeed, on each component of $S$ the $c$ restricted sections
have common zero set of the expected codimension. To see that no section
can vanish identically on a component, recall that any collection of at most $v-c$ sections
of ample line bundles there has nonempty common zero set, by intersecting successively
on positive-dimensional projective components. The other $c-1$ sections
would thus give a common locus of dimension at least $v-2c+1$, contrary
to the intersection hypothesis. Smoothness and the codimensions for
all restricted intersections follow from the same hypothesis.

Now take a finite list of very ample line bundles whose classes generate the $\Z$-submodule of $H^2(Y,\Z(1))$ generated by all divisor classes. This exists by Noetherianity since every line bundle is a difference of very ample ones in additive notation. For each product of $c$ classes from the list, repetitions allowed, take a complete intersection of independently chosen general representatives. Bertini applied successively to all smooth strata makes these an arrangement $B$. It can also be chosen transverse to any one specified arrangement. Write $V_0=Y-B$. Every member $S$ of an arrangement transverse to $B$ has class zero on $V_0$ at every level, since its class is a linear combination of the products just supported on $B$.

Starting with $V_0$, delete such members one by one. For the current open $U$ and next member $S$, every class in $H^{2r-2c}(S\cap U,R_a(r-c))$ extends to $U$ by (1) and the restriction statement. Its Gysin image is zero by the projection formula and $[S]|_U=0$. Thus every deletion induces an injection in degree $2r$.

Fix $B$ once. Given arbitrary $A$, choose another auxiliary arrangement $B'$ by the same recipe transverse separately to $A$ and to $B$. A class supported on $A$ is supported on $B'$ by the injections starting from $Y-B'$. It is then supported on $B$ by those starting from $Y-B$. Filtered colimits give the $D$ assertion.
\end{proof}

\begin{corollary}\label{products}
Under (1), the following are equivalent, without assuming invariance of $b$.
\begin{enumerate}
\item For unbounded $n$, $x_n$ is a finite sum of classes each supported on an arrangement. The arrangements may vary independently.
\item $b\otimes1$ lies in the span of products of $c$ divisor classes with $H^{2r-2c}(Y,\Q(r-c))$.
\end{enumerate}
The first condition may equally be imposed on $\ell^q b\bmod\ell^a$ with $a-q$ unbounded.
\end{corollary}
\begin{proof}
Theorem~\ref{arr} puts the sums on $B$. The fixed-support coefficient argument of Section~4 with $J_B$ puts $b\otimes1$ in $W_B$. We spell out why only the individual Gysin images contribute rationally. The Mayer--Vietoris spectral sequence for supports has
\[
 E_1^{-p,q}=\bigoplus_{|I|=p+1}H^q_{B_I}(Y,\Q(r))
 \ \Longrightarrow\ H^{q-p}_B(Y,\Q(r)),
\]
where $B_I$ is an intersection of members. By purity and smooth projectivity the entries have weight $q-2r$. Indeed define the finite diagram over a finite extension of $K$, spread the smooth projective strata and $Y$ over a common normal finite type base over the prime ring with $\ell$ inverted, and use a lift of geometric Frobenius at one closed point of good reduction. Use the same lift in the absolute Galois group of the function
field for the entire spectral sequence. Smooth proper base change and Deligne's theorem \cite{Weil} give the indicated weights for this single operator. For $q-p=2r$ and $p>0$ these are positive. The edge image from $p=0$ therefore has the entire image in the pure weight-zero target, since the quotient of the abutment by the edge image is filtered by
subquotients with no eigenvalue of weight zero. The quotient of the
target by the images of the individual terms still has weight zero. By weak Lefschetz and (1) each individual Gysin image is multiplication by the corresponding product. Conversely the products are supported on $B$. Clear denominators once for the finite-level assertion, killing any integral torsion discrepancy. Passing from a finite-level sum to $D$ uses $n=a-q$.
\end{proof}

For example let $d=4$, $r=2$, $c=1$ and suppose the geometric divisor space has rank one generated rationally by an ample class $L$ defined over $K$. An invariant $b$ admitting the arrangements above lies rationally in $L H^2(Y,\Q(1))$. Hard Lefschetz makes multiplication by $L$ injective there. Hence the unique preimage is invariant, and divisor Tate on $X$ alone suffices for algebraicity, in particular over finite fields by \cite{OpenAI}. A nonzero primitive class cannot have these supports at unbounded residual precision, since multiplication by $L^2$ on $H^2$ is an isomorphism. Thus even allowing many high-degree components does not address the primitive part in this example.

\paragraph{An isolated singularity changes the answer at every precision.}
Take the split quadric fourfold
\[
             Q:\quad x_0y_0+x_1y_1+x_2y_2=0\quad\text{in }\mathbf P^5
\]
and the disjoint planes $P=(x=0)$ and $P'=(y=0)$. The algebraic Tate class $b=[P]$ is supported on the ample section $x_0=0$, smooth away from its unique vertex. Yet no $\ell^q b\bmod\ell^a$ with $0\le q<a$ is a sum of classes supported on arrangements of smooth ample divisors on $Q$.

Indeed weak Lefschetz gives $H^2(Q,R_a(1))=R_a L$ for the hyperplane class $L$. In the proof of Theorem~\ref{arr} one can therefore take $B$ to be a single smooth hyperplane section. Its Gysin image in degree four is just $R_a L^2$, again by weak Lefschetz. Pairing with $P$ and $P'$ gives equal values on this image, since both planes have degree one. But the pairings with $\ell^q b$ are $(\ell^q,0)$. The self-intersection of $P$ is one by the normal exact sequence, which gives the normal bundle total Chern class $(1+L)^3/(1+2L)=1+L+L^2$. This rules out replacing even one singular support by such arrangements with any positive residual precision. It gives no counterexample to Tate.

\section{Singular supports one step from cycles}
Let $r\ge2$ and $c=r-1$. Suppose $x\in I_Z$, with $Z$ reduced and pure of codimension $c$. Choose $S\subset Z$ of codimension at least $r$ in $Y$ such that $Z^\circ=Z-S$ is smooth. A supported lift restricts by purity to $\alpha\in H^2(Z^\circ,D(1))$. On each component choose a smooth projective alteration $f:T\to Z_i$ of degree $d_i$, finite flat above the corresponding open after increasing $S$. Such choices exist by alterations, even of degree prime to $\ell$ \cite[Theorem 2.1]{SS}. Set $E=T-f^{-1}(Z^\circ)$ with reduced structure. Let $\rho$ be the order valuation of the boundary of $f^*\alpha$ in $H_E^3(T,D(1))$, zero for a zero boundary. Let $\lambda$ be the exponent valuation of $H^3(T,\Z(1))_{\rm tors}$.

\begin{proposition}\label{singular}
For these choices, with $J$ as in Section~4,
\[
             \ell^w x\in J,\qquad
             w=\max_i\big(v_\ell(d_i)+\rho_i+\lambda_i\big).
\]
If $x_n$ is a sum of such terms for which $n-\max w$ is unbounded, then $b\otimes1$ has rational coniveau at least $r-1$. Over a finite field $b$ is then rationally algebraic by Corollary~\ref{finite} and its proof.
\end{proposition}
\begin{proof}
By localization $\ell^\rho f^*\alpha$ extends to $H^2(T,D(1))$. Multiplication by $\ell^\lambda$ puts the extension in the rational image by the coefficient sequence. Push to $Y$. On $Y-S$ this gives the Gysin image of $d_i\ell^{\rho_i+\lambda_i}\alpha_i$ by proper compatibility with restriction and the projection formula for finite flat maps between smooth schemes. For the finite flat restriction $g_i$ we use the cohomological
pushforward between smooth varieties, so $g_{i*}g_i^*\alpha_i
=\alpha_i\cup g_{i*}1=d_i\alpha_i$ at each finite level, then by
passage to $D$. Here the degree in $g_{i*}1$ includes any inseparable
factor by compatibility with cycle classes. Writing $d_i=\ell^{a_i}u_i$
with $u_i$ a unit, multiply the $i$th pushforward by
$u_i^{-1}\ell^{w-a_i-\rho_i-\lambda_i}$. Summing gives the same
scalar $\ell^w$ on all components. The difference from $\ell^w x$ is supported on $S$ and thus comes from rational cycles by Lemma~\ref{res} and its proof. All rational pushforwards are supported in codimension at least $c$. The lattice argument of Theorem~\ref{torsion} finishes.
\end{proof}

In particular suppose the supports have dimension at least three and only isolated hypersurface double points with smooth projective tangent quadrics. Take $S$ to be exactly the singular locus and blow up those points. Locally the strict transform has equation $q(1,z)+t g(t,z)=0$ in a blowup chart, where $q$ is the quadratic initial form. Smoothness along $t=0$ follows from that of the projective quadric. The exceptional locus is a disjoint union of smooth quadrics of dimension at least two. Thus $H_E^3(T,D(1))=H^1(E,D)=0$ by purity and weak Lefschetz. Here $w$ is just the largest $\lambda_i$. The number of double points and the degrees may grow arbitrarily. No uniform bound for $\lambda_i$ is presumed. For the singular section of the split quadric above, projection from the vertex makes the resolution a projective line bundle over a split quadric surface, so $\lambda=0$ by the projective bundle formula.

\section{What a counterexample would have to do}
For a finite field, take $r=2$. If $b$ is not rationally algebraic, precisely one of the following occurs.
\begin{enumerate}
\item $m_1<\infty$. At the generic point the minimum logarithmic period is exactly $n-m_1-e_2$ for all large $n$. The bounded-height approach fails already on the function field.
\item $m_1=\infty$. The generic image in $D$-cohomology is zero at every precision. Nevertheless every divisorial presentation requires orbit size at least $\ell^{n-m_2-e_1}$ for large $n$. Moreover, if $x_n=\sum_j y_j$ with $y_j\in I_{Z_j}$ and $\codim Z_j\ge1$,
some $Z=Z_j$ has $t_Z\ge n-C$ for a fixed $C$. In particular $H^5_Z(Y,\Z(2))$ must have torsion of at least that exponent valuation.
\end{enumerate}
Indeed this follows from Theorems~\ref{exact} and \ref{torsion} and Corollaries~\ref{finite} and \ref{critical}. For the torsion bound, the projection of $b$ outside rational $N^1$ is nonzero by the finite-field argument. The constant is its divisibility in the projected lattice.

The second alternative illustrates why the generic point alone requires care. A sequence of varying opens giving zero at every finite level is compatible with a formally nonzero element in a nonseparated module. To exclude this for the direct limit of integral cohomologies of opens one needs a further argument. For related questions about completions and generic points see \cite[\S3]{Sch} and \cite[Theorem~1.2]{BS}.

\paragraph{A test of purely formal descent.}
Let $P=\Z$ act on a free $R_n$-module by the cyclic permutation of $\ell^h$ basis vectors $v_j$. There is an equivariant surjection to $R_n$ on which $\sigma$ acts by $u^s$, given by $v_j\mapsto u^{sj}$, precisely when $h+e_s\ge n$.
Indeed the final step around the orbit requires $u^{s\ell^h}=1$ in $R_n$. This realizes the threshold in a module with a permuted basis. In particular the existence of finite symbolic descriptions and of an equivariant quotient alone does not force a strict saving. This module is not asserted to arise from a variety.

\paragraph{Unresolved question.}
At each step with $m_c=\infty$, can one always construct lifts whose twisted symbol heights satisfy $n-h\to\infty$ along a subsequence? Theorem~\ref{step} would give the missing supports. Symbol generation alone leaves the height uncontrolled in our argument. No general proof or rational counterexample is obtained here.

\paragraph{Relation to previous work.}
The norm residue theorem and the coniveau localization sequence are classical inputs. Schreieder \cite{Sch} studies Frobenius on completed Milnor groups. Balkan--Schreieder \cite{BS} use generic-point cohomology of projective space to characterize the joint Tate and semisimplicity conjectures. Here we work with one class on its original variety and record the periods of its lifts in each successive codimension. The orbit arguments require no divisor Tate hypothesis. The comparison of
ordinary and strong coniveau in \cite{BO,SS} concerns images of maps
from smooth varieties. Our transverse result concerns kernels of
restriction at every finite level and uses a single auxiliary union
inside the given variety.

\paragraph{Preparation.}
OpenAI's ChatGPT assisted with developing the proofs, drafting, literature searches and separate adversarial reviews. Python was used to test the finite calculations. Author ORCID \href{https://orcid.org/0009-0002-7614-381X}{0009-0002-7614-381X}.

\end{document}